\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{18475B}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Sharp even frame potentials with a prescribed second moment},pdfauthor={Mahmoud Fakhry}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\en}{\mathcal E}
\newcommand{\T}{\mathsf T}
\newcommand{\M}{\mathsf M}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{\color{ink}\bfseries Sharp even frame potentials\\[2pt]with a prescribed second moment}
\author{Mahmoud Fakhry\\[2pt]{\small University of Nevada, Reno}\\[2pt]{\small\href{mailto:kfakhry@unr.edu}{\texttt{kfakhry@unr.edu}}}}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
For a finitely supported real random vector $X$ with prescribed second moment $C$, we minimize $\E\ip{X}{X'}^{2k}$, where $X'$ is an independent copy and $k\ge2$. Vector lengths and atom weights may vary. A polynomial minimization in the eigenvalues of $C$ determines the sharp value. We construct an attaining law by changing the weights and positions in a finite representation of a power of the Euclidean norm. The energy deficit splits exactly into a squared tensor distance and a scalar remainder. Both coefficients in the resulting variance bound are optimal when $\operatorname{rank} C\ge2$. In dimension $d$ at most $\binom{d+2k-1}{2k}$ atoms suffice.
\end{abstract}

\section{The problem}
Fix $d\ge1$ and a real symmetric positive semidefinite $d\times d$ matrix $C$. A law consists of finitely many points $x_s\in\R^d$ with weights $p_s\ge0$ summing to one. We prescribe the uncentred second moment and study the even frame potential
\[
 \sum_s p_s x_s x_s^\top=C,\qquad
 \en_k(X)=\sum_{s,t}p_sp_t\ip{x_s}{x_t}^{2k}.
\]
There is no bound on the number of points and no common-length assumption. If $C=0$, every point of positive weight is zero. We henceforth take $C\ne0$.

The spherical problem has a substantial literature. Ehler and Okoudjou \cite{EO} study probabilistic frame potentials on the sphere. Tan \cite{Tan} uses moment tensors and orthogonal invariance to obtain energy inequalities and refinements of Welch bounds. The constraint here fixes a full matrix and allows radial variation. For example, when $C$ is invertible, the substitution $X=C^{1/2}Y$ makes $\E YY^\top=I$ but changes the integrand to $(Y^\top C Y')^{2k}$. The eigenvalues still enter the optimization.

Our starting point is a finite representation of $\norm{x}^{2k}$ by even powers of linear forms. Such identities are classical \cite{Reznick}. We give a finite proof to make explicit which hypotheses the formal argument uses. Our main step is to choose a diagonal distortion by constrained minimization. Its stationarity equations become exactly the required second moments after reweighting. This gives both a feasible law and a tensor against which to measure every competitor.

\section{Main result}
Choose an orthogonal matrix $U$ with $UCU^\top=\diag(\lambda_1,\ldots,\lambda_d)$.
We use the coordinates $Y=UX$. Write $\M(Y)=\E Y^{\otimes 2k}$ with the Frobenius inner product on ordered tensor entries. Thus
\begin{equation}\label{tensor}
 \en_k(X)=\en_k(Y)=\norm{\M(Y)}_F^2.
\end{equation}
Indeed the inner product of two pure tensors is the corresponding power of the inner product.

A \emph{reference} consists of vectors $z_s$ and nonnegative weights $w_s$ satisfying
\begin{equation}\label{ref}
 \sum_s w_s\ip{z_s}{v}^{2k}=\norm{v}^{2k}
 \quad(v\in\R^d).
\end{equation}
These weights need not sum to one. For any such choice define
\begin{equation}\label{obj}
 H(b)=\sum_s w_s\left(\sum_i b_i^2 z_{si}^2\right)^k,
 \qquad h=\min_{\lambda\cdot b=1} H(b),\qquad L=h^{-1}.
\end{equation}

\begin{theorem}[\href{https://prove2.me/theorems/5a7c7763-c578-58c3-9354-27625a6fc562}{Lean statement}]\label{main}
Let $k\ge2$ be an integer. A reference exists and \eqref{obj} has a unique minimizer $b$. Each $b_i$ is nonnegative and $b_i=0$ precisely when $\lambda_i=0$. Set
\[
 r(y)=\sum_i b_i y_i^2.
\]
The minimum of $\en_k(X)$ is $L$. There is an attaining law $X_*$ with at most $\binom{d+2k-1}{2k}$ atoms, supported on $r(Ux)=1$. With $Y_*=UX_*$ and $\T=\M(Y_*)$, we have
\begin{equation}\label{target}
 \ip{\T}{v^{\otimes 2k}}=L r(v)^k\qquad(v\in\R^d).
\end{equation}
Every feasible law satisfies
\begin{align}
 \en_k(X)-L
 &=\norm{\M(Y)-\T}_F^2+
  2L\,\E\big[r(Y)^k-1-k(r(Y)-1)\big]\label{exact}\\
 &\ge \norm{\M(Y)-\T}_F^2+2L(k-1)\Var(r(Y)).\label{stab}
\end{align}
Equality $\en_k(X)=L$ holds exactly when $\M(Y)=\T$. For a fixed eigenbasis the value, the vector $b$ and the tensor $\T$ are independent of the reference. The coefficient $2L(k-1)$ is best possible even if the tensor term is omitted. If $C$ has rank at least two, the tensor coefficient $1$ is best possible even if the variance term is omitted.
\end{theorem}

For singular $C$ the support condition is an ellipsoid on its range. Indeed $\E Y_i^2=0$ forces $Y_i=0$ on every atom of positive weight. The tensor criterion allows distinct minimizing laws. For example the sign of any individual atom can be reversed without changing the even moments.

\section{Finite representations}
\begin{lemma}\label{compress}
A nonnegative combination of finitely many vectors in $\R^m$ can be written using at most $m$ of the original vectors.
\end{lemma}
\begin{proof}
Discard zero coefficients. If more than $m$ vectors remain, choose a nonzero dependence $\sum_s d_s v_s=0$, changing its sign to make some $d_s>0$. Subtract $t d_s$ from each coefficient $p_s$, where $t=\min_{d_s>0}p_s/d_s$. This preserves the sum and nonnegativity and removes at least one vector. Iterate.
\end{proof}
This is the finite conic reduction underlying positive cubature formulas, compare \cite{BT}. We will apply it twice with different coordinates.

\newpage
\begin{lemma}\label{rep}
There is a reference in \eqref{ref} with unit vectors $z_s$.
\end{lemma}
\begin{proof}
Consider all finite probability laws on the unit sphere. Apply Lemma~\ref{compress} to $(1,z^{\otimes 2k})$. Every possible moment tensor occurs with at most $1+d^{2k}$ points, allowing zero weights. The product of the corresponding closed simplex and spheres is compact. Hence some law minimizes the squared tensor norm. Write $P$ for its tensor.

For any orthogonal map $V$ the rotated law has tensor $Q=V^{\otimes 2k}P$ with the same norm. The equal mixture has tensor $(P+Q)/2$, whose squared norm is $\norm{P}_F^2-\norm{P-Q}_F^2/4$. Minimality forces $P=Q$. A reflection interchanges any two distinct unit vectors, so $\ip{P}{v^{\otimes 2k}}$ has one value $a$ on the sphere. At an atom of positive mass the diagonal contribution to this expression is positive and the other contributions are nonnegative. Thus $a>0$. Divide the masses by $a$ and use homogeneity to obtain \eqref{ref}.
\end{proof}

\section{Constructing the optimizer}
Fix a reference. Testing \eqref{ref} on a coordinate vector gives $\sum_s w_s z_{si}^{2k}=1$ for every $i$. Hence $H(b)\ge |b_i|^{2k}$. A minimizing sequence on the nonempty hyperplane in \eqref{obj} is bounded, so a minimum is attained and $h>0$.

Write $q_s=\sum_i b_i^2 z_{si}^2$ at a minimizer. Differentiating $H$ in the feasible direction $e_i-\lambda_i b$ gives
\begin{equation}\label{station}
 b_i\sum_s w_s q_s^{k-1}z_{si}^2=\lambda_i h .
\end{equation}
Indeed $\partial_i H=2k b_i\sum_s w_s q_s^{k-1}z_{si}^2$ and $b\cdot\nabla H=2kH$. The sum in \eqref{station} is nonnegative and is strictly positive whenever $b_i\ne0$, since some $w_s z_{si}^{2k}>0$. This proves the asserted signs and zero pattern.

Let $D=\diag(b)$ and $g_s=D^{1/2}z_s$. Give index $s$ mass $p_s=w_s q_s^k/h$, and on indices with $q_s>0$ set $v_s=g_s/\sqrt{q_s}$. If $q_s=0$, then $g_s=0$ and $p_s=0$, so the location can be any point of $r=1$. These masses sum to one. Moreover
\begin{align}
 r(v_s)&=1, &
 \sum_s p_s v_{si}^2
 &=\frac{b_i}{h}\sum_s w_s q_s^{k-1}z_{si}^2=\lambda_i,\label{diag}\\
 \sum_s p_s\ip{v_s}{v}^{2k}
 &=\frac1h\sum_s w_s\ip{z_s}{D^{1/2}v}^{2k}
 =Lr(v)^k.\label{poly}
\end{align}
The first identity uses $g_s^\top Dg_s=q_s$. In the second line the normalization of each vector cancels its factor $q_s^k$ in the mass.

Now multiply each coordinate of the random point by an independent uniform sign. The mixed second moments vanish, \eqref{diag} is unchanged, and \eqref{poly} is preserved because its right side is invariant under coordinate sign changes. This yields the desired second-moment matrix in diagonal coordinates.

To reduce the support, apply Lemma~\ref{compress} to all degree-$2k$ monomials, indexed by the multisets of size $2k$ from $d$ coordinates. This preserves the top tensor using at most $\binom{d+2k-1}{2k}$ original points. On $r=1$, any monomial $m$ of degree $2j-2$ satisfies
\[
 m(y)=\sum_i b_i m(y)y_i^2.
\]
Thus preservation of degree $2j$ implies preservation of degree $2j-2$. Descending to degree zero preserves both the second moment and total mass. Denote the compressed random vector by $Y_*$ and put $X_*=U^\top Y_*$. This proves feasibility and \eqref{target}.

\section{The energy deficit and its sharp constants}
Averaging \eqref{target} first over $Y_*$ and then over $Y$ gives
\[
 \norm{\T}_F^2=L,\qquad \ip{\T}{\M(Y)}=L\,\E r(Y)^k.
\]
By the constraint, $\E r(Y)=\lambda\cdot b=1$. Expanding $\norm{\M(Y)-\T}_F^2$ and using \eqref{tensor} gives \eqref{exact}. For $u\ge0$,
\[
 u^k-1-k(u-1)=(u-1)^2\sum_{j=0}^{k-2}(k-1-j)u^j
 \ge(k-1)(u-1)^2.
\]
This proves \eqref{stab} and optimality. The equality criterion follows from \eqref{stab} in one direction and \eqref{tensor} in the other. In particular any two constructions give the same $L$ and $\T$. Evaluating \eqref{target} at $e_i$ determines $b_i$ as the nonnegative $k$th root of $\ip{\T}{e_i^{\otimes 2k}}/L$. This also proves uniqueness in \eqref{obj} for each reference.

\paragraph{Radial coefficient.}
For $t>1$ use $\sqrt t\,Y_*$ with probability $1/t$ and zero otherwise. The second moment is unchanged. The variance of $r$ is $t-1$ and the energy is $t^{2k-2}L$. Consequently the ratio of energy excess to variance tends to $2L(k-1)$ as $t\downarrow1$.

\paragraph{Tensor coefficient.}
Give $e_i/\sqrt{b_i}$ mass $\lambda_i b_i$ for each positive $\lambda_i$. These masses sum to one and yield the required second moment. Here $r=1$, so the deficit equals the squared tensor gap. For distinct $i,j$ with $\lambda_i,\lambda_j>0$, the polynomial of the axis law has no mixed term in $v_i^{2k-2}v_j^2$. In \eqref{target} that coefficient is $Lk b_i^{k-1} b_j>0$. The gap is therefore positive. This concludes the proof of Theorem~\ref{main}.\hfill$\square$

\section{The fourth moment and two checks}
The quartic case gives a short way to compute the answer without first constructing a reference. For $k=2$, comparing the coefficients of $v_i^4$ and $v_i^2v_j^2$ in \eqref{ref} gives $\sum_s w_s z_{si}^4=1$ and $\sum_s w_s z_{si}^2z_{sj}^2=1/3$ for $i\ne j$. Consequently
\[
 H(b)=\tfrac13\left[\left(\sum_i b_i^2\right)^2+2\sum_i b_i^4\right].
\]
Put $u=b/\norm{b}$ and $H_0=1+2\sum_i u_i^4$. Equation~\eqref{station} reduces to
\[
 \lambda_i=c u_i(1+2u_i^2),\qquad \sum_i u_i^2=1,\qquad
 c=\frac{1}{\norm{b}H_0},\qquad L=3c^4 H_0^3.
\]
For fixed $c>0$, the nonnegative root for each positive $\lambda_i$ decreases continuously from infinity to zero as $c$ increases from zero to infinity. Hence the normalization determines $c$ by a scalar equation. The fully symmetric fourth tensor is related to the implicit closure construction for orientation tensors in \cite{KSB}. The optimization here prescribes the second moment of variable-length vectors and measures the energy gap.

For a rank-one matrix with positive eigenvalue $a$, the constraint gives $b_1=1/a$ in the active coordinate, so $L=a^{2k}$. For $C=I_d/d$ and $k=2$, permutation symmetry of the displayed quartic polynomial and uniqueness give $b_i=1$ for every $i$. Thus $L=3/[d(d+2)]$, consistent with the spherical frame potential \cite{EO}.

\section{Matrix reduction and Lean statements}
For completeness we describe the diagonalization argument used in the formal proof. Choose pairwise distinct numbers $a_i$ and maximize
\[
   \sum_i a_i u_i^\top C u_i
\]
over orthogonal matrices with rows $u_i^\top$. Compactness gives a maximum. For $i\ne j$ replace the two rows by
\[
 \frac{u_i+t u_j}{\sqrt{1+t^2}},\qquad
 \frac{t u_i-u_j}{\sqrt{1+t^2}}.
\]
Writing $B_{ij}=u_i^\top C u_j$, maximality gives
\[
 (a_i-a_j)\big[(B_{jj}-B_{ii})t^2+2B_{ij}t\big]\le 0
 \quad(t\in\R).
\]
The linear coefficient must vanish, so $B_{ij}=0$. Positivity gives $B_{ii}\ge0$. Orthogonal changes of coordinates preserve all dot products, and testing the second moment against every vector transports the entire quadratic constraint in both directions.

\paragraph{Lean statements.}
The \href{https://prove2.me/missions/Sharp_even_frame_potentials_with_a_prescribed_second_moment}{Prove2Me mission} records seven proved statements for finite laws.
The \href{https://prove2.me/theorems/5a7c7763-c578-58c3-9354-27625a6fc562}{main theorem} gives the attaining law, the minimum and the deficit formulas for a nonzero prescribed matrix.
The supporting results establish the \href{https://prove2.me/theorems/71f2caf0-1dfa-5ff6-9855-324b61fd6ed5}{existence of a finite reference}, the \href{https://prove2.me/theorems/62c1fa2c-f6af-59a6-bd53-7e6a75316f27}{orthogonal reduction} and the \href{https://prove2.me/theorems/17ab431b-ebb9-5d34-b27b-de5d17e5687d}{zero-matrix case}.
In eigenbasis coordinates they also establish \href{https://prove2.me/theorems/ceab6190-0dc5-52b1-928b-d2d82b1bdd27}{uniqueness of the extremal data} and sharpness of the \href{https://prove2.me/theorems/264734d4-2fb4-5e89-8e41-a81561c62b06}{radial coefficient} and the \href{https://prove2.me/theorems/a7b55a10-e66d-5dad-b525-9eaeedb465e3}{tensor coefficient}. The fourth-moment calculations in Section~6 illustrate the general result.

\paragraph{Acknowledgment.}
OpenAI Codex assisted with developing the arguments, writing and checking the Lean formalization, and drafting the manuscript.

\end{document}